\ifdefined\pdftrailerid\pdftrailerid{}\pdfinfoomitdate=1\fi
\documentclass[11pt,a4paper]{amsart}
\usepackage{xcolor}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,tabularx,array,tikz,mathtools,enumitem}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{float}
\usepackage{hyperref}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{blueink}{inkblue}
\colorlet{teal}{softteal}
\colorlet{rust}{treered}
\colorlet{paper}{white}

\allowdisplaybreaks[2]
\newcommand{\prf}[2]{\hyperref[#1]{#2}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\poly}{\mathcal P}

\newcommand{\D}{\partial}

\newcommand{\op}{\mathrm{op}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\schn}[2]{\|#1\|_{S_{#2}}}
\newcommand{\mm}{\mathfrak m}
\definecolor{JournalInk}{RGB}{24,58,96}
\hypersetup{colorlinks=true,linkcolor=JournalInk,citecolor=JournalInk,urlcolor=JournalInk,
 pdfauthor={Eren Ercan},pdftitle={Sharp constants for batch and sequential empirical Bayes estimation},bookmarksnumbered=true,bookmarksdepth=2}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{researchquestion}{Question}
\title[Sharp empirical Bayes constants]{Sharp constants for batch and sequential empirical Bayes estimation}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}

\begin{abstract}
For bounded normal means, the minimax total regret relative to the Bayes rule is asymptotic to \(\tfrac12(\log n/\log\log n)^2\). When each decision is made on arrival, the equivalent is \((\log n)^3/(6(\log\log n)^2)\). For Poisson means in \([0,h]\) both expressions are multiplied by \(h\). We determine the constants for polynomial targets in every fixed dimension, including Gaussian mixing laws with tails of order \(\exp(-t^\alpha)\), \(\alpha>2\). The batch constants hold also for deterministic arrays against the permutation oracle. For sub-Gaussian priors we determine the batch and sequential orders for every polynomial. For decisions based on prescribed overlapping samples we obtain a uniform sum formula. A delay of $cn$ observations, $0<c\le1$, multiplies the batch constant by $c+\log(1/c)$.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Suppose \(\theta_1,\ldots,\theta_n\) are independent with common unknown law \(G\) on \(\R^d\). Given these parameters the observations are independent. In the Gaussian experiment \(X_i\sim N(\theta_i,I_d)\). In the Poisson experiment the coordinates of \(X_i\) are independent Poisson variables with respective means \(\theta_{ij}\). We estimate \(P(\theta_i)\) in squared Euclidean loss for a fixed polynomial map
\[
 P(\theta)=\sum_{|\beta|\le r} c_\beta\theta^\beta,\qquad
 c_\beta\in\R^m,\qquad \deg P=r\ge1 .
\]
The dimensions and polynomial are fixed. We use \(\beta!=\prod_j\beta_j!\), \(|\beta|=\sum_j\beta_j\) and natural logarithms.

Write \(f_G\) for the observation density or mass function, \(m_G(x)=\E_G[P(\theta)\mid X=x]\), and \(\mm(G)=\E_G\|P(\theta)-m_G(X)\|^2\). Total regret is the excess over \(n\mm(G)\), equivalently
\[
  \sum_{i=1}^n \E_G\|\widehat T_i-m_G(X_i)\|^2 .
\]
Let \(R_n\) denote the infimum of its supremum over the indicated class of priors when each decision uses all \(n\) observations. Let \(A_n\) denote the same quantity when decision \(i\) uses only \(X_1,\ldots,X_i\). The prior is fixed throughout the sequence.

\begin{thm}\label{entry1}\label{orig101-1}\label{th:main}
Consider any of the following classes, with all constants fixed and positive.
\begin{enumerate}[leftmargin=1.6em,itemsep=1pt]
\item Gaussian observations, all priors on a bounded Borel set with nonempty interior.
\item Gaussian observations, all priors satisfying
\(\int\exp((\|\theta\|/s)^\alpha)\dd G(\theta)\le 2\), with \(\alpha>2\).
\item Poisson observations, all priors on \(\prod_{j=1}^d[0,h_j]\).
\end{enumerate}
Put \(\gamma=1-2/\alpha\) in case 2 and \(\gamma=1\) otherwise. Set
\[
  K_n=\frac{\log n}{\gamma\log\log n},\qquad q=d+r,\qquad
  C_P=\frac{1}{q!}\sum_{|\beta|=r}\beta!\,\norm{c_\beta}^2
  \begin{cases}1&\text{Gaussian},\\ h^\beta&\text{Poisson}.\end{cases}
\]
Then
\begin{equation}\label{eq:main}
  R_n\sim C_P K_n^q,\qquad
  A_n\sim \frac{C_P}{q+1} K_n^q\log n .
\end{equation}
\end{thm}

For instance \(P(\theta)=\theta\) in the bounded Gaussian problem gives \(C_P=d/(d+1)!\). The support size does not enter the leading constant as long as an open ball of fixed radius is available. For a scalar power \(\theta^r\) the Gaussian constant is \(1/(r+1)\), and the Poisson constant is \(h^r/(r+1)\).

\begin{table}[H]

\centering\small
\caption{Table of results. The last column links to the arguments.}\label{tab:results}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.265\linewidth} >{\raggedright\arraybackslash}X >{\raggedleft\arraybackslash}p{.146\linewidth}@{}}
\toprule
Input or hypotheses & Conclusion & Proofs\\
\midrule
Gaussian or Poisson observations, bounded parameters&Leading constants for all polynomial targets, in batch and on arrival&\prf{sec:lower}{\ref*{th:main}}\\
Gaussian mixing, \(\alpha>2\)&Effective degree multiplied by \(\alpha/(\alpha-2)\)&\prf{sec:gauss}{\S2}, \prf{sec:lower}{\S4}\\
Deterministic arrays&Same batch equivalents against the separable and permutation oracles&\prf{sec:compound}{\ref*{th:comp}}\\
Gaussian mixing, \(\alpha=2\)&Orders \(\log^{d+r}n\) and \(\log^{d+r+1}n\) for degree \(r\)&\prf{sec:sg}{\ref*{th:sg}}\\
Unknown mixing law&Asymptotic trace of polynomial differentiation&\prf{lem:trace}{\ref*{lem:trace}}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.99cm,y=.90cm,font=\small,>=Stealth]
\node[anchor=west,font=\itshape,text=blueink] at (.25,5.38) {Which degrees contribute at time \(t\)?};
\fill[teal!14] (1.15,1.05)--(7.2,1.05)--(7.2,4.8)--cycle;
\foreach \v in {1,...,7}{
 \pgfmathsetmacro{\yy}{1.05+3.75*\v/8}
 \pgfmathsetmacro{\xx}{1.15+6.05*\v/8}
 \draw[teal, line width=.75pt] (\xx,\yy)--(7.2,\yy);
 \fill[teal] (\xx,\yy) circle (1.6pt);
}
\draw[rust,thick] (1.15,1.05)--(7.2,4.8);
\draw[->,thick] (1.15,1.05)--(7.65,1.05);
\draw[->,thick] (1.15,1.05)--(1.15,5.04);
\node at (.87,.83) {\(0\)};
\node at (.78,4.8) {\(1\)};
\node at (7.2,.77) {\(1\)};
\node at (4.42,.49) {\(\log t/\log n\)};
\node[rotate=90] at (.44,2.89) {\(j/K_n\)};
\node[rotate=29, text=rust] at (3.5,3.12) {\(t\approx n^{j/K_n}\)};
\node[anchor=west,font=\itshape,text=blueink] at (8.3,5.38) {Scalar normal means};
\node[anchor=west] at (8.3,4.53) {Degree \(j\) costs \(j/t\) once visible.};
\node[anchor=west,text=teal] at (8.3,3.68) {Batch \quad\(\displaystyle\int_0^1 x\dd x=\frac12\)};
\node[anchor=west,text=teal] at (8.3,2.34) {Sequential \(\displaystyle\int_0^1 x(1-x)\dd x=\frac16\)};
\node[anchor=west,align=left] at (8.3,.91) {The segment at height \(x\) has length\\\(1-x\) in logarithmic time.};
\end{tikzpicture}
\caption{Each horizontal segment shows the part of the sequence in which a perturbation of a given degree can be learned. The right edge gives the batch constant. Integrating the lengths gives the sequential constant. The lower bound uses all the segments in one prior family, with a single distribution of its coefficients.}\label{fig:time}
\end{figure}

\paragraph{Relation to earlier bounds.}
Robbins \cite{c101-rob} introduced the empirical Bayes problem. Polyanskiy and Wu \cite[Theorems 1 and 2]{c101-pw} obtained the scalar lower orders for normal means and matching orders for Poisson means. Their Section 4 and Lemma 13 ask about the loss of deciding sequentially when the same unknown prior must work at every time. For bounded normal means Chen and Wu \cite[Corollary 5]{c101-cw} obtained the minimax order using polynomial differentiation, and Hundrieser and Manole \cite{c101-hm} obtained the order for the constrained nonparametric maximum likelihood estimator. Kang, Polyanskiy and Teh \cite[Theorems 1 and 2]{c101-kpt} treat powers and more general functions. Liu \cite[Corollary 3]{c101-liu} obtains the rate for sub-Gaussian mean estimation in every fixed dimension and treats a wider range of heavier tails. Section~\ref{sec:sg} includes that mean rate and gives the orders for polynomial targets.

Our proof counts the variance contributed by each degree. In the upper bound the correct inner product depends on the unknown law, but the leading trace is independent of that law. In the lower bound each degree has its own information scale. This yields both constants in Figure~\ref{fig:time}.

\paragraph{From one decision to many.}
Let \(L_t\) be the minimax integrated squared error for estimating \(m_G\) from \(t\) observations, evaluated on an independent test point. Any measurable decision for that point may be viewed as a random function of its value. By singling out a uniformly chosen coordinate, or applying the same rule with each coordinate held out, one obtains \(R_n=nL_{n-1}\) \cite[Lemma 5]{c101-pw}. Randomization can be averaged out under squared loss. The sequential upper bound follows by summing the one-step bounds, since
\begin{equation}\label{eq:sum}
 \sum_{t=3}^n K_t^q/t\sim K_n^q\log n/(q+1).
\end{equation}
This follows by integration with \(u=\log t\). To reverse this inequality one needs a common lower bound construction.

\section{The Gaussian upper bound}\label{sec:gauss}
We first take \(G\) supported in the ball of radius \(M\ge1\). Write \(\phi\) for the standard Gaussian density and put
\[
 g(x)=f_G(x)/\phi(x)=\int e^{x\cdot\theta-\|\theta\|^2/2}\dd G(\theta),
 \qquad w=\phi/g,\qquad m_G=P(\D)g/g .
\]
Here \(P(\D)\) replaces each variable by its partial derivative. We may subtract \(P(0)\) throughout. Let \(\poly_k\) be the space of polynomials of total degree at most \(k\), of dimension \(D_k=\binom{k+d}{d}\).

\begin{lem}\label{entry2}\label{orig101-2}\label{lem:trace}
If \(M\log(k+2)=o(\sqrt k)\), then, in \(L^2(w)\),
\[
  \|P(\D)|_{\poly_k}\|_{\op}=O(k^{r/2}),\quad
  \|P(\D)|_{\poly_k}\|_{\HS}^2
   =\binom{k+d}{d+r}\sum_{|\beta|=r}\beta!\,\|c_\beta\|^2
        +o(k^{d+r}) .
\]
The squared Hilbert--Schmidt norm sums the squared norms of the images of an orthonormal basis.
\end{lem}
\begin{proof}
Let \(D_i\) be differentiation on \(\poly_k\), \(X_i\) compressed multiplication by \(x_i\), and \(U_i\) compressed multiplication by \(\D_i\log g\), whose modulus is at most \(M\). Integration by parts gives
\begin{equation}\label{eq:adj}
 D_i^*=X_i+U_i-D_i .
\end{equation}
In an orthonormal basis ordered by degree, \(D_i\) is strictly upper triangular, hence the strictly upper part of \(X_i+U_i\). This is the differentiation matrix argument of Chen and Wu \cite[Lemma 9 and Appendix B]{c101-cw}.

For a unit polynomial \(v\) orthogonal to lower degrees and of degree \(j\), Euler's identity gives \(\langle v,x\cdot\nabla v\rangle=j\). Integrating the divergence of \(xv^2w\) shows that
\[
 \|\,|x|v\|^2\le d+2j+M\|\,|x|v\| .
\]
Multiplication by \(x_i\) connects only equal or adjacent degrees. On each degree the compression of \(X_i\) within that degree equals the negative of the corresponding block of \(U_i\), by \eqref{eq:adj}. Thus \(\|X_i\|=O(\sqrt k)\) and the strictly upper part across different degrees has the same bound. The strict triangular part of a matrix of size \(D_k\) has norm at most \(\lceil\log_2(2D_k)\rceil\) times its norm, by recursively bisecting the index interval and keeping disjoint off-diagonal blocks at each depth. This bounds the within-degree terms and the contribution of \(U_i\) by \(O(M\log(k+2))\). It proves the operator estimate.

For the trace expand \(\tr((D^\beta)^*D^\eta)\) for \(|\beta|=|\eta|=r\) using \eqref{eq:adj}. Terms with a \(U_i\) cost \(O(D_k M k^{r-1/2})\). In all other terms the rightmost \(r\) differentiations leave space for every subsequent multiplication, so the compressions have no effect. A further differentiation strictly lowers the final degree and gives zero trace. Only \(x^\beta\D^\eta\) remains. In the monomial basis its trace vanishes unless \(\beta=\eta\), when it equals
\begin{equation}\label{eq:comb}
 \sum_{|\nu|\le k,\ \nu\ge\beta}\frac{\nu!}{(\nu-\beta)!}
 =\beta!\binom{k+d}{d+r}.
\end{equation}
Multiply the one-variable generating functions \(\beta_i! z^{\beta_i}/(1-z)^{1+\beta_i}\) and sum through degree \(k\). Terms from lower orders of \(P\) are \(O(D_k k^{r-1/2})\), proving the assertion.
\end{proof}

\subsection{A fit with the leading variance}
For \(n\) training observations take \(k=\lceil(1+\delta)K_n\rceil\) with fixed \(\delta>0\). In the bounded case \(M\) is fixed. In case 2 use \(M=C(\log n)^{1/\alpha}\) with a sufficiently large fixed \(C\). Both obey the trace hypothesis.

Write \(H_\nu\) for the product probabilists' Hermite polynomial divided by \(\sqrt{\nu!}\), orthonormal in \(L^2(\phi)\). Then
\[
 g=\sum_\nu a_\nu H_\nu,\quad a_\nu=\frac{\E_G\theta^\nu}{\sqrt{\nu!}},
 \qquad \sum_{|\nu|=j}a_\nu^2\le M^{2j}/j! .
\]
Let \(g_k\) be its truncation. We give details of the error estimates since the degree multiplier in the theorem comes from them. The bounds
\[
 e^{-M|x|-M^2/2}\le g(x)\le e^{M|x|},\qquad
 \|v\|_{L^4(\phi)}\le e^{C_d(j+1)}\|v\|_{L^2(\phi)}\quad(v\in\poly_j)
\]
suffice. For the second bound apply the coefficient formula to
\(e^{tx-t^2/2}\) on \(|t|=\sqrt{l}\) for degree \(l\ge1\). It gives
\(|H_l(x)|\le e^{\sqrt{l}|x|+l/2}\), and multiplication, Gaussian integration and Cauchy--Schwarz give the assertion. Differentiation through order \(r\) costs \(O((j+1)^{r/2})\) on degree \(j\) in \(L^2(\phi)\). Thus for any fixed \(A\),
\begin{equation}\label{eq:tail}
 \int\big(|g-g_k|^2+\|P(\D)(g-g_k)\|^2\big)e^{A(M|x|+M^2)}\phi(x)\dd x
 \le e^{O(k+M^2)}(M^2/k)^k\le n^{-1-\delta/2}
\end{equation}
for all large \(n\), by summing the geometric majorant of the Hermite tail. Indeed \(k\log(k/M^2)=(1+\delta+o(1))\log n\).

Use \(\lfloor n/\log(k+2)\rfloor\) observations for a pilot. In the ball \(|x|\le T\sqrt k\) with large fixed \(T\), estimate \(f_G\) by the histogram on cubes of side \(k^{-2}\), divide by \(\phi\), and clip to the two bounds on \(g\) above. Call the result \(b\), and set \(b=1\) outside. Uniformly on the ball, \(b/g=1+o(1)\) except with probability \(O(n^{-4})\). Indeed all intersecting cubes have probability at least \(e^{-C_T k}=n^{-o(1)}\), there are polynomially many in \(k\), and \(|\nabla\log f_G|\le |x|+M\). Use the binomial deviation bound at relative error \(1/k\).

Fit a polynomial \(\widehat g\in\poly_k\) by solving, for all \(v\in\poly_k\),
\begin{equation}\label{eq:fit}
  \int \widehat g v\,\phi/b=\frac1{n'}\sum_{j\text{ outside pilot}}\frac{v(X_j)}{b(X_j)},
\end{equation}
where \(n'\sim n\) is the remaining size. The Gram matrix is positive definite. On the pilot event both quadratic forms with weights \(\phi/b,\ \phi g/b^2\) equal the form with weight \(w\) within relative \(o(1)\) on \(\poly_k\). To see the tail assertion, for \(\|v\|_{L^2(\phi)}=1\) the integral of \(v^2\phi e^{A(M|x|+M^2)}\) outside the ball is at most \(e^{C_d k+O_A(M^2)-cT^2k}\) by the fourth moment bound and Cauchy--Schwarz. Inside, \(1/g\ge e^{-o(k)}\). Take \(T\) large.

In a \(w\)-orthonormal basis the conditional covariance of the coefficients in \eqref{eq:fit} is therefore bounded above by \((1+o(1))I/n\), by sandwiching the second form between inverse Gram matrices. The conditional mean is the \(\phi/b\)-projection of \(g\), hence differs from \(g_k\) in \(L^2(w)\) by \(O(n^{-1/2-\delta/4})\) using \eqref{eq:tail}. The trace lemma and \eqref{eq:tail} now yield, conditionally,
\[
 \E\|\widehat g-g\|_{L^2(w)}^2=O(k^d/n),\quad
 \E\|P(\D)(\widehat g-g)\|_{L^2(w)}^2\le(C_P+o(1))k^q/n.
\]

Use \(P(\D)\widehat g/\widehat g\) when the denominator is positive and zero otherwise, projecting the answer onto a ball of radius \(U=C_P'(1+M)^r\) containing the target range. On \(|\widehat g-g|\le\eta g\) the pointwise error is at most
\((\|P(\D)(\widehat g-g)\|+U|\widehat g-g|)/((1-\eta)g)\).
Elsewhere it is at most \(2U|\widehat g-g|/(\eta g)\). Take \(\eta\downarrow0\) slowly enough that \(U/\eta=o(k^{r/2})\). Since \(f_G/g^2=w\), the triangle inequality in mean square proves the claimed upper bound after letting \(\delta\downarrow0\). The exceptional pilot event costs at most \(4U^2 O(n^{-4})\).

For case 2, the same procedure applies to the original law. Couple it to the conditional prior on the ball of radius \(M\), replacing a draw only when it exceeds \(M\). With \(C\) large the probability of a replacement in the training and test sample and the omitted \(2r\)-moment are \(O(n^{-10})\). Clipping bounds the change of risk by \(o(n^{-1})\), using Cauchy--Schwarz. Concavity of \(\mm\), the infimum of linear risks, bounds the original oracle risk below by the retained mass times the conditional oracle risk. This completes the Gaussian upper bound.

\section{The Poisson upper bound}\label{sec:poisson}
For \(y\in\N_0^d\) and a function \(f\) on the count lattice write
\[
 (Tf)(y)=\sum_{1\le|\beta|\le r} c_\beta\frac{(y+\beta)!}{y!}\,f(y+\beta).
\]
Take \(P(0)=0\) as before. With \(f=f_G\), direct substitution gives \(m_G=Tf/f\) on the support. Estimate \(f\) by the empirical frequencies \(F\) from \(n\) training observations. Use \(TF/F\) on \(|y|\le k=\lceil(1+\delta)K_n\rceil\), with zero for undefined ratios or larger counts, and project onto a fixed ball of radius \(U\) containing the target range.

Where \(|F-f|\le\eta f\), the denominator argument from Section~\ref{sec:gauss} applies. The complementary event costs at most \(4U^2\eta^{-2}\E|F(y)-f(y)|^2/f(y)\) in integrated risk at \(y\) with \(f(y)>0\). The sum of the density variance terms before this factor is at most \(D_k/n\). For the numerator, different \(\beta\)'s use disjoint cells in each draw. Hence
\begin{align*}
 \sum_{|y|\le k,\ f(y)>0}\frac{\E\|T(F-f)(y)\|^2}{f(y)}
 &\le\frac1n\sum_{|y|\le k}\sum_{1\le|\beta|\le r}
       \|c_\beta\|^2\frac{(y+\beta)!}{y!}h^\beta\\
 &= (C_P+o(1)) k^q/n .
\end{align*}
Indeed the ratio for a single monomial is a posterior moment bounded by \(h^\beta\). Formula \eqref{eq:comb} with the index shifted gives the sum. The omitted probability is at most \(\Prob(\operatorname{Pois}(\sum h_j)>k)\le n^{-1-\delta/2}\). Take \(\eta=k^{-1/4}\) and then \(\delta\downarrow0\). These variance bounds hold also for independent observations with different parameters when \(f\) is their average mass function, since subtraction of the individual squared expectations can only decrease the variance.

\begin{researchquestion}\label{entry3}\label{orig101-3}
If decisions may stop at data-dependent times subject to a bound on the expected total delay, is the optimal leading regret obtained by a deterministic schedule? In the bounded Gaussian experiment, what is its dependence on the delay budget?
\end{researchquestion}

\section{One lower bound for all decision times}\label{sec:lower}
We construct a family of mixing laws with coordinates indexed by multi-indices \(\nu\), \(1\le|\nu|\le k\). The one-observation information matrix is bounded above by a multiple of the identity with multiplier tending to one. The permissible interval of that coordinate shrinks with degree, and its width determines when the coordinate contributes to the regret.

\subsection{A bound for a random parameter}
Let \(\lambda=(\lambda_\nu)\) have independent coordinates on \([-a_\nu,a_\nu]\) with densities \(a_\nu^{-1}\cos^2(\pi u/(2a_\nu))\). Suppose the observation densities \(f_\lambda\) dominate \((1-o(1))f_0\) for a fixed reference density \(f_0\), and their Fisher information matrices are bounded above by \((1+o(1))I\), uniformly in the family. The subscript 0 here denotes a reference experiment, which need not belong to the family. Put
\(v_\nu=\E_\lambda\partial_{\lambda_\nu}m_{G_\lambda}\) in \(L^2(f_0;\R^m)\). For any rule based on \(t\) training observations and the test value,
\begin{equation}\label{eq:vt}
 \E_\lambda\E_{G_\lambda}\|\widehat T-m_{G_\lambda}(X)\|^2
 \ \ge\ (1-o(1))\sum_\nu
 \frac{\|v_\nu\|_{L^2(f_0)}^2}{(1+o(1))t+\pi^2/a_\nu^2}.
\end{equation}
Indeed integrate out the test point against the common lower density. Regard the rule as a random element of this fixed function space. Its error has expected product with the joint score of the training observations and \(\lambda_\nu\) equal to \(v_\nu\), by integration by parts with zero boundary term. The score covariance is bounded by the diagonal matrix of the denominators, since each prior density has information \(\pi^2/a_\nu^2\). Subtract from the error the sum of the scores times \(v_\nu\) divided by these denominators and use nonnegativity of the expected squared norm. This proves \eqref{eq:vt}, the needed form of the van Trees inequality. In the families below all parameters are bounded for each fixed \(n\), so clipping the rule and differentiating the displayed integrals is justified by Gaussian or Poisson tails and the common lower density.

\subsection{Prescribing finitely many moments}
We use a simple polynomial fact. On \([-1,1]^d\) or \([0,1]^d\) with uniform probability \(U\), each \(|\nu|\le L\) admits a polynomial \(b_\nu\) such that
\begin{equation}\label{eq:inverse}
 \int u^\eta b_\nu(u)\dd U(u)=\one_{\{\eta=\nu\}}\quad(|\eta|\le L),
 \qquad \|b_\nu\|_\infty\le e^{C_d(L+1)}.
\end{equation}
Take the coefficient of \(x^\nu\) in the reproducing kernel \(\sum_{|\eta|\le L}Q_\eta(x)Q_\eta(u)\) of the product orthonormal Legendre polynomials. The coefficient sum in absolute value of a normalized degree \(j\) Legendre polynomial is bounded by \(e^{C(j+1)}\) by the three-term recurrence, including after \(x\mapsto2x-1\). This proves the bound and reproduction gives the identity.

\subsection{Gaussian directions}\label{sec:dirs}
For a bounded parameter set translate an interior cube to the origin, translating the observations and the polynomial accordingly. Its leading coefficients remain unchanged. Take \(U_R\) uniform on \([-R,R]^d\), with \(R\) a fixed interior radius in case 1 and \(R=k^{1/\alpha}\) in case 2. Write \(\beta_0=0\) or \(1/\alpha\), respectively, so \(R\asymp k^{\beta_0}\). Take \(L=3k\), \(\varepsilon=e^{-Ak}\) and
\begin{align}
  G_\lambda&=(1-\varepsilon)\delta_0+\varepsilon U_R+
       \sum_\nu\lambda_\nu\Delta_\nu,\quad
 \frac{\dd\Delta_\nu}{\dd U_R}(\theta)
      =\sqrt{\nu!}R^{-|\nu|} b_\nu(\theta/R),\label{eq:Gdir}\\
  a_\nu&=e^{-A'k} R^{|\nu|}/\sqrt{\nu!} .\nonumber
\end{align}
Choose \(A\) sufficiently large, then \(A'\) still larger. By \eqref{eq:inverse} all directions have mass zero and the continuous part lies between \(\varepsilon U_R/2\) and \(2\varepsilon U_R\). The tail constraint follows from \((\sqrt d R/s)^\alpha=O(k)\) in case 2.

Let \(g_\lambda=f_\lambda/\phi\) and \(u_\nu=\partial_{\lambda_\nu}g_\lambda\). Its Hermite series agrees with \(H_\nu\) through degree \(L\). In fact uniformly for \(1\le|\nu|\le k\),
\begin{equation}\label{eq:Hgood}
  \|u_\nu-H_\nu\|_4+
  \|P(\D)(u_\nu-H_\nu)\|_4\le e^{-ck\log k},
\end{equation}
where the norms use \(\phi\). To verify this, \(\|\Delta_\nu\|_{\TV}\le e^{Ck} k^{(1/2-\beta_0)k}\) in total variation norm. The fourth norm bound of Section~\ref{sec:gauss} bounds the tail by
\[
 \|\Delta_\nu\|_{\TV}
 \sum_{j>L} e^{C(j+1)}(j+1)^{r/2}(\sqrt d R)^j/\sqrt{j!}.
\]
Its logarithm is at most \(-2(1/2-\beta_0)k\log k+O(k)\).

Take \(f_0=\phi\). We have \(g_\lambda\ge1-\varepsilon\). Orthogonality and \eqref{eq:Hgood} give the information bound since, for any vector \(v\),
\[
 \int\frac{(\sum v_\nu u_\nu)^2}{g_\lambda}\phi
 \le (1-\varepsilon)^{-1}(1+o(1))\sum v_\nu^2.
\]
After subtracting the constant from \(P\), the fourth norms of \(g_\lambda-1\) and \(P(\D)g_\lambda\) are bounded by \(C\varepsilon(1+R)^r e^{C_d R^2}\), by integrating a single exponential. Since \(H_\nu\) and \(P(\D)H_\nu\) have fourth norms at most \(e^{Ck}\), increasing \(A\) if needed gives
\[
  \partial_{\lambda_\nu}m_{G_\lambda}
  =\frac{P(\D)u_\nu}{g_\lambda}
     -\frac{(P(\D)g_\lambda)u_\nu}{g_\lambda^2}
  =P(\D)H_\nu+O_{L^2(\phi)}(e^{-ck}).
\]
For fixed \(\nu\), different derivatives give orthogonal Hermites. Thus \(\|v_\nu\|^2\) differs by \(O(e^{-c'k})\) from
\begin{equation}\label{eq:nu}
 B_\nu=\sum_{0<|\beta|\le r,\ \beta\le\nu}
         \|c_\beta\|^2\frac{\nu!}{(\nu-\beta)!}\,\omega_\beta ,
 \qquad \omega_\beta=1\quad\text{in the Gaussian case}.
\end{equation}

\subsection{Poisson directions}
Continue to subtract \(P(0)\). Let \(f_0=p\) be the product Poisson mass at parameter \(h\), and \(U_h\) uniform on the box. Start with \((1-\varepsilon)\delta_h+\varepsilon U_h\), with the choices of \(L,\varepsilon\) as above. Using \eqref{eq:inverse} on the unit cube, take
\[
 \frac{\dd\widetilde\Delta_\nu}{\dd U_h}(\theta)
 = e^{\sum_i\theta_i}\frac{\nu!\sqrt{p(\nu)}}{h^\nu} b_\nu(\theta/h),
 \qquad
 \Delta_\nu=\widetilde\Delta_\nu-d_\nu\delta_h,\quad
 d_\nu=\int\dd\widetilde\Delta_\nu .
\]
The vector quotient in the argument of \(b_\nu\) is componentwise. Add \(\sum\lambda_\nu\Delta_\nu\) to the starting prior with \(a_\nu=e^{-A'k}/\sqrt{\nu!}\). Since the density before centring is bounded by \(e^{Ck}\sqrt{\nu!}\), the result is a probability measure with mass \(1-O(\varepsilon)\) at \(h\). Every component mass on the box is bounded by \(e^{\sum h_i}p\), so \(f_\lambda/p=1+O(\varepsilon)\) uniformly and \(m_{G_\lambda}=P(h)+O(\varepsilon)\).

Write \(\widetilde u_\nu\) for the observation mass induced by \(\widetilde\Delta_\nu\). Through \(|y|\le L\) it equals \(e_\nu(y)=\sqrt{p(\nu)}\one_{\{y=\nu\}}\). Both \(\widetilde u_\nu-e_\nu\) and \(T(\widetilde u_\nu-e_\nu)\) have norm \(O(e^{-ck\log k})\) in the space with squared norm \(\sum_y |u(y)|^2/p(y)\). Indeed \(|\widetilde u_\nu(y)|\le e^{Ck}\sqrt{\nu!}\,p(y)\), and application of \(T\) costs at most a constant in this pointwise envelope since the factorial cancels. The errors are supported on \(|y|>L-r\), where the Poisson tail is \(\exp(-3k\log k+O(k))\). In particular \(d_\nu=\sqrt{p(\nu)}+O(e^{-ck\log k})\). The mass directions after centring are therefore the orthogonal projection of the orthonormal vectors \(e_\nu\) off the unit vector \(p\), up to exponentially small errors. This proves the information bound.

In the derivative of \(Tf_\lambda/f_\lambda\) the centring term cancels to leading order because \(Tp=P(h)p\). Thus \(v_\nu=(Te_\nu-P(h)e_\nu)/p+O_{L^2(p)}(e^{-ck})\). Distinct shifts have disjoint supports, all separate from \(\nu\). It follows that \(\|v_\nu\|^2\ge B_\nu-O(e^{-c'k})\) with \(\omega_\beta=h^\beta\) in \eqref{eq:nu}. In particular a reference parameter at the upper corner can give the maximal variance in every leading direction simultaneously.

\subsection{Summing the information bounds}
\begin{proof}[Completion of Theorem~\ref{th:main}]\label{proof:main}
Take \(k=\lfloor K_n\rfloor\). Uniformly for \(1\le j=|\nu|\le k\), the two constructions give
\[
  \log(\pi^2/a_\nu^2)=\gamma j\log k+O(k)
   =\left(j/k+o(1)\right)\log n .
\]
Here \(\log\nu!=j\log k+O_d(k)\) also when some indices are small. By \eqref{eq:comb},
\(\sum_{1\le|\nu|\le l} B_\nu=C_P l^q+O((l+1)^{q-1})\).
At \(t=n-1\) each summand in \eqref{eq:vt} through degree \((1-\delta)k\) has denominator at most \((1+o(1))n\). Multiplying by \(n\) and letting \(\delta\) decrease to zero gives the batch lower bound.

Use the same distribution of \(\lambda\) for every decision. Summing \eqref{eq:vt} for \(t=0,\ldots,n-1\) and bounding the decreasing sum by its integral gives, for degree \(j\), a reciprocal-denominator sum at least
\[
  (1-o(1))\log(1+n a_\nu^2/\pi^2)
   \ge (1-j/k-o(1))\log n .
\]
The lower bound can be truncated at zero. Summation by parts gives
\(\sum_\nu B_\nu(1-|\nu|/k)=k^{-1}\sum_{l=0}^{k-1}\sum_{1\le|\nu|\le l}B_\nu
 \sim C_P k^q/(q+1)\).
This proves the sequential lower bound against a single hidden prior drawn at the start. The upper bounds follow from Sections~\ref{sec:gauss} and~\ref{sec:poisson} and \eqref{eq:sum}.
\end{proof}

\subsection{Decisions with a delay}
The common choice of mixing law also handles different information budgets within a single experiment.

\begin{cor}\label{entry4}\label{orig101-4}\label{scheduled}
Under Theorem~\ref{th:main}, suppose decision $i$ can use a prescribed set of $m_i$ observations including its own. For any fixed $\eta>0$, uniformly over all such sets with $n^\eta\le m_i\le n$, the minimax total regret is
\[
 (1+o(1))C_P\sum_{i=1}^n K_{m_i}^q/m_i .
\]
In particular, if $m_i=\min(n,i+\lfloor cn\rfloor)$ with $0<c\le1$, its ratio to batch regret tends to $c+\log(1/c)$. With delay $\lfloor n^\alpha\rfloor$, $0<\alpha<1$, the ratio to sequential regret tends to $1-\alpha^{q+1}$.
\end{cor}
\begin{proof}
For the upper bound apply the one-decision rule with $m_i-1$ training observations. For the lower bound keep the same prior at scale $k=\lfloor K_n\rfloor$ throughout. Fix $\delta\in(0,1)$. For $j\le(1-\delta)K_{m_i}$ the information estimate above gives
\[
 \log(\pi^2/a_\nu^2)\le(1-\delta+o(1))\log m_i,
\]
uniformly since $\log\log m_i=\log\log n+O_\eta(1)$. Thus the denominator in \eqref{eq:vt} is at most $(1+o(1))m_i$ on this range. Summing the degree weights gives the claimed lower bound with a factor $(1-\delta)^q$. Let $\delta$ tend to zero. Overlap between the prescribed sets plays no role because the risk is additive.

For proportional delay the uncapped terms give the integral of $1/u$ from $c$ to one after dividing by $C_PK_n^q$. The capped terms contribute $c$. For power delay subtract the initial sum through $\lfloor n^\alpha\rfloor$ in \eqref{eq:sum}. The capped terms are negligible and $K_{\lfloor n^\alpha\rfloor}/K_n\to\alpha$.
\end{proof}

\section{Deterministic arrays and the permutation oracle}\label{sec:compound}
Fix \(\theta_1,\ldots,\theta_n\) with empirical measure \(G\) in the indicated class. The separable oracle uses \(m_G\) on each observation. Its total risk is \(n\mm(G)\). The permutation oracle knows the multiset of parameters and uses the posterior means obtained after a uniform random permutation. Its risk is the minimum among permutation-equivariant rules with access to the multiset~\cite{GR}, by symmetrization and conditional expectation. This comparison goes back to the compound decision problem of Robbins~\cite{Robbins51}. For recent bounds see Han and Niles-Weed \cite{c101-hnw} and Liang and Han \cite[Theorems 1.9 and 1.11]{c101-lh}.

\begin{thm}\label{entry5}\label{orig101-5}\label{th:comp}
For each class in Theorem~\ref{th:main} the minimum worst-case total squared risk minus the corresponding oracle risk is asymptotic to \(C_P K_n^q\), for either oracle.
\end{thm}
\begin{proof}
We give the comparison details because a training sample drawn from an array has a different empirical prior from the sample it predicts. Write \(p_i=f_{\delta_{\theta_i}}\), \(f=n^{-1}\sum_i p_i\), \(P_i=P(\theta_i)\), and \(U\ge1\) for the deterministic target bound used in the upper proof. In case 2 each \(\|\theta_i\|\le s(\log(2n))^{1/\alpha}\), so the same \(M,U\) work. In particular \(U^2=o(k^r)\).

We will use numbers \(c_i\in(0,1]\) and a common density \(p_*\) with
\begin{equation}\label{eq:minor}
 p_i\ge c_i p_*,\qquad
 \frac1n\sum_i c_i^{-1}\int p_i^2/f\le C .
\end{equation}
In the Poisson model take the point mass at zero and \(c_i=e^{-\sum h_j}\). The envelope \(\sup_{\theta\le h}p_\theta\) is bounded by \(e^{\sum h_j}p_h\), and \(\sum_i p_i^2/(nf)\) is at most this envelope. In the Gaussian model use \(N(0,\frac12 I)\) and \(c_i=2^{-d/2}e^{-\|\theta_i\|^2}\), by completing the square. A fixed ball contains at least half the empirical mass, so \(f(x)\ge c\phi(x)e^{-C|x|}\). Integration gives \(\int p_i^2/f\le C e^{C\|\theta_i\|^2}\). Both Gaussian classes bound the average of this last exponential with any fixed coefficient.

\paragraph{Cost of revealing the other observations.}
In the permuted experiment let \(I\) denote the label at the first position. Each other label \(i\) independently uses the common density with probability \(c_i\), otherwise its residual density. Give the oracle the labels and positions of all residual draws. The remaining candidates form a set \(J\) consisting of \(I\) and the common draws. Once these positions are known the other values give no further information about \(I\). Here is a convenient reference law for \(J\). Include each \(i\) independently with probability \(c_i\) and put
\[
   Z=\sum_{i\in J}p_i/c_i,\qquad
   V=\sum_{i\in J}p_i(P_i-m_G)/c_i.
\]
The joint density of \(J\) and the first observation under the revealed experiment relative to this reference law and the observation base measure is \(Z/n\), since forcing \(i\) into \(J\) costs a factor \(1/c_i\). The gain over the separable rule per coordinate is at most
\(\E\int\|V\|^2/(n Z)\), with zero at \(Z=0\).
On \(Z\ge nf/2\) use \(\E V=0\) and independence to bound the integral in expectation by \(C U^2/n\) using \eqref{eq:minor}. On \(Z<nf/2\) use \(\|V\|\le2UZ\) and \(Z\le 2(Z-nf)^2/(nf)\). The variance of \(Z\) gives the same bound. Thus even the permutation oracle improves total risk by at most \(C U^2=o(k^q)\).

\paragraph{Training on the complement of a small group.}
Choose a uniform holdout \(H\) of size \(\lfloor n/\log(k+2)\rfloor\). Use the remaining indices \(T\) for training. A rule for every coordinate is obtained by averaging the predictions conditional on that coordinate belonging to \(H\). By Jensen's inequality its average risk is bounded by the expected average risk on \(H\). Write \(G_J,f_J,m_J\) for the empirical law, mixture and oracle of a group \(J\). For \(J=H,T\) the without-replacement variance formula and \eqref{eq:minor} give
\begin{equation}\label{eq:minor2}
 \E\int \frac{(f_J-f)^2+U^{-2}\|f_Jm_J-fm_G\|^2}{f}
 \le C/|J|.
\end{equation}
Here and below terms on \(\{f=0\}\) are zero. Subtract the numerator identity for \(m_G\), using \(\|m_J\|\le U\). It follows that
\[
 \E\|\sqrt{f_J}-\sqrt f\|_2^2\le C/|J|,\qquad
 \E\|m_J-m_G\|_{L^2(f)}^2\le C U^2/|J|.
\]
For any fitted rule \(b\) bounded by \(U\), replace \(\sqrt{f_J}(b-m_J)\) by \(\sqrt f(b-m_G)\) in joint mean square at a cost in norm \(O(U/\sqrt{|J|})\). This transfers the prediction error from \(T\) to \(H\) with a change \(o(\sqrt{k^q/n})\) in norm. Moreover \(\E\mm(G_H)\le\mm(G)\) by concavity.

It remains to check the fitting risk against \(m_T\). The Poisson argument already applies. In the Gaussian case first choose a random pilot of the prescribed size from \(T\) and denote its complement in \(T\) by \(J\). On the ball of Section~\ref{sec:gauss}, the pilot histogram divided by \(\phi\) estimates \(g_J=f_J/\phi\) uniformly within relative \(o(1)\), except with probability \(O(n^{-4})\). In detail, for each intersecting cube the averages of its component probabilities over both groups differ from the full \(T\)-average by at most \(n^{-1/4}\) except with exponentially small probability in \(n^{1/3}\). This follows from the bounded-difference martingale for sampling without replacement, whose increments for the group sum have modulus at most one. The independent pilot indicators give the same bound for their observed average. The cube probability lower bound \(n^{-o(1)}\) and within-cube variation bound finish the comparison. Conditional on the partition and pilot, the mean of \eqref{eq:fit} uses \(g_J\) and the covariance is bounded by the same average second moment as before. The trace argument applies uniformly to \(G_J\). Formula \eqref{eq:minor2} applies also to this uniform subset, so the error transfers directly from \(J\) to \(H\). This proves the upper bounds.

\paragraph{Lower bound.}
Draw the array independently from \(G_\lambda\) in Section~\ref{sec:lower}. The expected separable oracle risk is at most \(n\mm(G_\lambda)\), by concavity. In the bounded cases the array always qualifies. For case 2 fix \(k=\lfloor K_n\rfloor\). The exponential moment summands have mean at most \(3/2\) for large \(n\) and are bounded by \(e^{Ck}=n^{o(1)}\). Hoeffding's inequality puts the exceptional probability below \(\exp(-n^{1-o(1)})\). Clipping to a ball containing all eligible targets and all constructed targets bounds the total loss on the exception by \(O(n U^2)\). Hence the integrated lower bound survives restriction to eligible arrays.
\end{proof}

\section{The sub-Gaussian boundary}\label{sec:sg}
At \(\alpha=2\) the prior may put mass at distance comparable with \(\sqrt{\log n}\) in the region being estimated. The pilot need no longer be relatively accurate everywhere. We keep the trace argument by bounding moments of matrices in place of their largest singular values.

\begin{thm}\label{entry6}\label{orig101-6}\label{th:sg}
In the Gaussian model with \(\E_G e^{\|\theta\|^2/s^2}\le2\), for any fixed \(s>0\) and \(P\) of degree \(r\ge1\),
\[
 R_n\asymp(\log n)^{d+r},\qquad A_n\asymp(\log n)^{d+r+1}.
\]
Constants may depend on \(s,d,P\).
\end{thm}

\begin{proof}
For the lower bound take \(R=\sqrt k\) in \eqref{eq:Gdir}, \(L=D_0 k\) with a large fixed integer \(D_0\). Since \(\sqrt{\nu!}R^{-|\nu|}\le1\), the variation bound is at most \(e^{C_d L}\). The series following \eqref{eq:Hgood} now gives an error \(\exp(-\tfrac12 L\log D_0+O_{d,r}(L))\), so choose \(D_0\) sufficiently large. Next choose \(A,A'\) large as before, in particular dominating the fixed exponential growth in the fourth norms and the tail moment. We have \(\pi^2/a_\nu^2\le e^{Ck}\). With \(k=\lfloor c\log n\rfloor\) for small \(c>0\) these costs are at most \(\sqrt n\). Summing \eqref{eq:vt} from \(t=\lceil\sqrt n\rceil\) to \(n-1\), or using it just at \(t=n-1\), gives the two lower orders.

For the upper bound truncate to \(M=C_s\sqrt{\log n}\) as before, and take \(k=\lceil C_0\log n\rceil\) with \(C_0\) sufficiently large. The first bound in \eqref{eq:tail} is then at most \(n^{-10}\) for the fixed weights needed below, since \(k/M^2\) can be made arbitrarily large. Write \(f=\phi g\), \(a=k^{d/2}/n,\ F=f+a\) and \(w_0=\phi^2/F\). In the first half of the sample form a histogram \(h\) on cubes of side \(k^{-1/2}\), and set \(b=(h+a)/\phi\) in \eqref{eq:fit}. Let \(u=F/(h+a)\). Uniformly for each fixed \(p>0\),
\begin{equation}\label{eq:mom}
   \sup_x\E\big(u(x)^p+u(x)^{-p}\big)\le C_p .
\end{equation}
Indeed \(\|\nabla\log F\|\le C\sqrt k\): inside \(|x|\le C'\sqrt k\) use the mixture score, and outside use \(f(x)\le C_d e^{-(|x|-M)^2/2}\) and the floor \(a\), taking \(C'\) large. Thus \(F\) varies by a bounded factor in a cube. Up to constants, \(u\) is \((1+\E Z)/(1+Z)\) for a binomial count \(Z\). Positive moments of the normalized count follow by factorial moments, and the reverse moments follow by splitting at \(\E Z/2\) and applying the binomial lower tail bound.

Work in a \(w_0\)-orthonormal basis of \(\poly_k\), and let \([v]\) be compressed multiplication by \(v\). For \(p\ge1\) denote the Schatten norm by \(\schn{A}{p}^p=\tr|A|^p\). For positive \(v\), Jensen's inequality on each eigenvector gives
\[
 \tr[v]^p\le\tr[v^p],\qquad \tr([v]^{-p})\le\tr[v^{-p}].
\]
Thus \(G=[u]\), its inverse and \(B_0=[(f/F)u^2]\) have expected \(p\)-th powers of these norms at most \(C_pD_k\). Conditional on the pilot, the coefficient covariance in \eqref{eq:fit} is at most \(C G^{-1}B_0G^{-1}/n\).

For clarity we verify the differentiation bound underlying this estimate. Now
\(D_i+D_i^*=[2x_i+\D_i\log F]\). Its operator norm is \(O(\sqrt k)\) by the Euler calculation of Lemma~\ref{lem:trace}, with \(2x+\nabla\log F\) in place of \(x+\nabla\log g\). Strict upper triangular truncation is bounded on \(S_p\) for each dyadic \(p\ge2\). Here is a short proof. At \(p=2\) this is immediate. For \(T\) the strict upper part of \(A\), the entries of \(T^*T\) on and above the diagonal are those of \(T^*A\). The diagonal projection is contractive by averaging diagonal signs. The bound at \(p\) and Schatten H\"older therefore give
\[
  \schn T{2p}^2=\schn{T^*T}p
      \le C_p\schn{T^*A}p
      \le C_p\schn T{2p}\schn A{2p}.
\]
It follows that \(\schn{D_i}p\le C_p\sqrt k\,D_k^{1/p}\). Taking a dyadic index at least \(8r\) and using H\"older, including identity factors when needed, yields \(\schn{P(\D)}8\le C k^{r/2} D_k^{1/8}\) componentwise.

Consequently the expected integrated variance for \(P(\D)\widehat g\) in \(L^2(w_0)\) is bounded, componentwise with \(T=P(\D)\), by
\[
 \frac Cn \E\tr(T G^{-1} B_0 G^{-1} T^*)\le C k^r D_k/n .
\]
Indeed take Schatten indices \(8,8,2,8,8\), then the same exponents in expectation. With \(T=I\) the bound is \(C D_k/n\).
The squared bias from \(g-g_k\) is negligible. Explicitly, the vector of inner products of the tail against the basis with weight \(uw_0\) has norm at most \(\|u(g-g_k)\|_{L^2(w_0)}\). Its fourth moment is at most \(C n^{-20}\) by \eqref{eq:mom}, Cauchy--Schwarz and \eqref{eq:tail}, since \(w_0\le w\). Applying \(G^{-1}\) and \(T\) costs only polynomial factors in \(k\) in mean square by the preceding fourth moment bounds. The unprojected derivative tail is covered directly by \eqref{eq:tail}.

On \(f\ge a\), \(\phi^2/f\le2w_0\). The clipped ratio argument with \(\eta=1/2\) and \(U=O(k^{r/2})\) bounds the integrated error there by \(C k^{d+r}/n\). The region \(f<a\) has probability \(O(k^d/n)\): use its volume inside \(|x|\le C'\sqrt k\) and the Gaussian tail outside. Clipping completes the proof, and summation gives the sequential upper bound.
\end{proof}

\begin{researchquestion}\label{entry7}\label{orig101-7}
For fixed \(s>0\), what is the leading constant in \(R_n/(\log n)^2\) for scalar normal means with \(\E e^{\theta^2/s^2}\le2\)? At this scale multiplication by the posterior mean can contribute to the leading trace in \eqref{eq:adj}, and the construction in Section~\ref{sec:dirs} has an exponential cost of the same order as the available information.
\end{researchquestion}


\begin{thebibliography}{99}
\bibitem{c101-cw} J. Chen and Y. Wu. Sharp regret--Hellinger bounds and optimal rates for Gaussian empirical Bayes via polynomial approximation. \href{https://arxiv.org/abs/2605.02070v2}{arXiv:2605.02070v2}.
\bibitem{c101-hnw} Y. Han and J. Niles-Weed. Approximate independence of permutation mixtures. \href{https://arxiv.org/abs/2408.09341}{arXiv:2408.09341}.
\bibitem{c101-hm} S. Hundrieser and T. Manole. Minimax optimality of the NPMLE for Gaussian mixtures in Hellinger distance. \href{https://arxiv.org/abs/2610.30109}{arXiv:2610.30109}.
\bibitem{c101-kpt} B. Kang, Y. Polyanskiy and A. Teh. Function estimation in the empirical Bayes setting. \href{https://arxiv.org/abs/2601.18689}{arXiv:2601.18689}.
\bibitem{c101-lh} Y. Liang and Y. Han. Sharp mean-field analysis of permutation mixtures and permutation-invariant decisions. \href{https://arxiv.org/abs/2509.12584}{arXiv:2509.12584}.
\bibitem{c101-liu} J. Liu. Sharp minimax rates for estimating Gaussian mixture scores under tail constraints. \href{https://arxiv.org/abs/2612.20249}{arXiv:2612.20249}.
\bibitem{c101-pw} Y. Polyanskiy and Y. Wu. Sharp regret bounds for empirical Bayes and compound decision problems. \href{https://arxiv.org/abs/2109.03943v2}{arXiv:2109.03943v2}.
\bibitem{c101-rob} H. Robbins. An empirical Bayes approach to statistics. \emph{Proc. Third Berkeley Symp. Math. Statist. Probab.} 1 (1956), 157--163.
\bibitem{Robbins51} H. Robbins. Asymptotically subminimax solutions of compound statistical decision problems. \emph{Proc. Second Berkeley Symp. Math. Statist. Probab.} (1951), 131--148.
\bibitem{GR} E. Greenshtein and Y. Ritov, \emph{Asymptotic efficiency of simple decisions for the compound decision problem}, \href{https://arxiv.org/abs/0802.1319}{arXiv:0802.1319} (2008).
\end{thebibliography}
\end{document}